\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,alltt,graphicx,needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\setlist{itemsep=4pt,topsep=6pt}
\AtBeginDocument{%
  \abovedisplayskip=13pt plus 3pt minus 3pt
  \belowdisplayskip=13pt plus 3pt minus 3pt
  \abovedisplayshortskip=8pt plus 3pt
  \belowdisplayshortskip=11pt plus 3pt minus 2pt}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{maintheorem}{Theorem}{Theorems}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Rp}{\R_{>0}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Aff}{Aff}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\id}{id}

\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\ip}{\langle}{\rangle}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\tr}{\simeq}
\newcommand{\fr}[2]{[\,#1\,]_{#2}}
\newcommand{\fs}{\boxplus}
\newcommand{\dc}{\operatorname{dec}}
\newcommand{\can}{\operatorname{can}}
\newcommand{\lean}[1]{\texttt{\small #1}}

\title[Framed differences of convex bodies]{Framed differences of convex bodies and\\ the classification of self-framing families}
\author{Comlan Alain Tsigbe}
\date{23 December 2026}
\subjclass[2020]{Primary 52A20; Secondary 22E15, 57S20, 68V20}
\keywords{framed position, framed difference, framed sum, convex body, Minkowski addition, self-framing family, formal verification}

\begin{document}

\begin{abstract}
In the calculus of framed positions a difference keeps the frame in which it was measured, and the framed sum of the two opposite differences of $A$ and $B$ returns $A+B$. We determine all families of convex bodies in $\R^n$ in which this calculus can be carried out with affine frames and Minkowski addition. Let a closed group of affine maps that contains all translations act transitively on a family of convex bodies closed under Minkowski addition. We prove that there are a decomposition $\R^n=V_1\oplus\dots\oplus V_k$ and convex bodies $K_i$ in $V_i$ such that the members of the family are exactly the sums $t+\lambda_1K_1+\dots+\lambda_kK_k$ with $\lambda_i>0$. This proves the conjecture on self-framing families stated in an earlier article, without its uniqueness assumption. The proof is carried out in the calculus itself. Its main step is that the coordinates of two opposite framed differences cancel up to an error of second order, whereas a summand of a body would produce an error of first order. We also give explicit formulas for framed differences and sums, and we determine all groups that act simply transitively. The classification and the basic identities have been verified in the Lean~4 proof assistant.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Framed differences}
The two differences $a-b$ and $b-a$ of two numbers add up to $0$, and nothing can be recovered from them about $a+b$. The calculus of framed positions \cite{Tsi26} keeps the origin of each difference. The framed difference $\Delta(a,b)=\fr{a-b}{b}$ is the coordinate $a-b$ together with the origin $b$ from which it was measured, the framed sum $\fs$ adds the positions that two framed objects describe, and
\[
\Delta(a,b)\fs\Delta(b,a)=\fr{a+b}{0}.
\]
The same calculus works for objects that are more than points, provided that every object can serve as a frame for the others. Axis-parallel rectangles are an example. The corner and the sides of a rectangle $B$ define coordinates in the plane, a second rectangle $A$ can be read in them, and the framed sum of the two readings is the Minkowski sum $A+B=\{x+y : x\in A,\ y\in B\}$; see \cref{fig:frames}.

\begin{figure}[t]
\centering
\includegraphics{figures/fig1.pdf}
\caption{Framed differences and the framed sum for $A=[0,3]\times[0,2]$ and $B=[2,\frac72]\times[1,5]$, with the unit square $K_0$ as reference body. (a)~The two rectangles. (b)~The rectangle $A$ read in the frame of $B$. (c)~The rectangle $B$ read in the frame of $A$. (d)~The framed sum of the two differences is the Minkowski sum $A+B=[2,\frac{13}2]\times[1,7]$, read in the frame of $K_0$.}\label{fig:frames}
\end{figure}

This article answers the question which other shapes have this property. Let $\Aff(\R^n)$ be the group of invertible affine maps. A \emph{convex body} is a compact convex set with nonempty interior.

\Needspace{9\baselineskip}
\begin{definition}[{\cite[Definition~12.1]{Tsi26}}]\label{def:self}
A family $\cK$ of convex bodies in $\R^n$ is \emph{self-framing} if there is a closed subgroup $H$ of $\Aff(\R^n)$, containing all translations, such that
\begin{enumerate}[label=(\arabic*)]
\item\label{it:add} $A+B\in\cK$ for all $A,B\in\cK$;
\item\label{it:inv} $h(A)\in\cK$ for all $h\in H$ and $A\in\cK$;
\item\label{it:simple} for all $A,B\in\cK$ there is a unique $h\in H$ with $h(A)=B$.
\end{enumerate}
\end{definition}

Fix a reference body $K_0\in\cK$, and for $B\in\cK$ let $\varphi_B\in H$ be the map with $\varphi_B(K_0)=B$. The coordinate of $A$ in the frame of $B$ and the framed difference are
\[
L_B(A)=\varphi_B^{-1}(A),\qquad \Delta(A,B)=\fr{L_B(A)}{B},
\]
and $\Delta(A,B)\fs\Delta(B,A)$ represents $A+B$ \cite[Proposition~12.2]{Tsi26}. Condition~\ref{it:simple} makes the frames unique, but the calculus only needs that frames exist. We therefore call $\cK$ \emph{homogeneous} under $H$ if it is nonempty and satisfies \ref{it:add}, \ref{it:inv} and
\begin{enumerate}[label=(\arabic*$'$),start=3]
\item\label{it:trans} for all $A,B\in\cK$ there is $h\in H$ with $h(A)=B$.
\end{enumerate}

\subsection{Results}
Let $\R^n=V_1\oplus\dots\oplus V_k$ with all $V_i\neq0$, let $\pi_i$ be the projection onto $V_i$ along the other summands, and let $K_i$ be a convex body in the vector space $V_i$. The family of \emph{generalised boxes} of $K_1,\dots,K_k$ is
\begin{equation}\label{eq:box}
\cK(K_1,\dots,K_k)=\Bigl\{t+\sum_{i=1}^k\lambda_iK_i \;:\; t\in\R^n,\ \lambda_1,\dots,\lambda_k>0\Bigr\}.
\end{equation}
It is self-framing with the group $H_0$ of all maps
\[
x\longmapsto t+\sum_{i=1}^k\lambda_i\pi_i(x),\qquad t\in\R^n,\ \lambda_i>0 .
\] Conjecture~12.4 of \cite{Tsi26} states that there are no other self-framing families; it was proved there for $n=1$.

\begin{maintheorem}[Classification]\label{thm:A}
Let $H$ be a closed subgroup of $\Aff(\R^n)$, $n\ge1$, containing all translations, and let $\cK$ be a family of convex bodies in $\R^n$ that is homogeneous under $H$. Then there are an integer $k$ with $1\le k\le n$, a decomposition
\[
\R^n=V_1\oplus\dots\oplus V_k
\]
into nonzero subspaces and convex bodies $K_i$ in $V_i$ such that
\[
\cK=\cK(K_1,\dots,K_k).
\] The subspaces $V_i$ are unique up to order, and each $K_i$ is unique up to translation in $V_i$ and positive dilatation.
\end{maintheorem}

\begin{figure}[t]
\centering
\includegraphics{figures/fig5.pdf}
\caption{Members of three families to which the calculus applies: (a)~the homothets of one body, (b)~the parallelograms with two fixed side directions, (c)~the cylinders over homothets of a disc. By \cref{thm:A} it applies neither to (d)~the stadiums, which are closed under addition but cannot be carried to each other, nor to (e)~the ellipses, which can be carried to each other but whose sums (solid) are in general not ellipses.}\label{fig:gallery}
\end{figure}

In particular every self-framing family consists of generalised boxes (\cref{fig:gallery}). For these families the calculus is explicit.

\begin{maintheorem}[The calculus]\label{thm:C}
Let $\cK=\cK(K_1,\dots,K_k)$ with the group $H_0$ and the reference body $K_0=K_1+\dots+K_k$. For two members
\[
A=a+\sum_i\alpha_iK_i,\qquad B=b+\sum_i\beta_iK_i
\]
of $\cK$ we have
\begin{align}
\Delta(A,B)&=\Bigl[\,\sum_i\beta_i^{-1}\pi_i(a-b)+\sum_i\frac{\alpha_i}{\beta_i}K_i\Bigr]_B,\label{eq:diff}\\
\Delta(A,B)\fs\Delta(B,A)&=\Bigl[\,a+b+\sum_i(\alpha_i+\beta_i)K_i\Bigr]_{K_0}.\label{eq:sum}
\end{align}
In particular the size coordinates $\alpha_i/\beta_i$ and $\beta_i/\alpha_i$ of two opposite framed differences are inverse to each other.
\end{maintheorem}

The group is not determined by the family. On the family of discs in the plane one may add to the homothety of ratio $\lambda$ the rotation of angle $c\log\lambda$; the framed differences then also carry an angle. For a convex body $K_i$ in $V_i$ let $\Sym(K_i)$ be the compact group of all $\sigma\in\GL(V_i)$ for which $\sigma(K_i)$ is a translate of $K_i$.

\begin{maintheorem}[The groups]\label{thm:B}
Let $\cK=\cK(K_1,\dots,K_k)$. The closed subgroups of $\Aff(\R^n)$ that contain all translations, preserve $\cK$ and act simply transitively on it are exactly the groups
\[
H_\rho=\Bigl\{x\mapsto t+\sum_{i=1}^k\lambda_i\,\rho_i(\lambda)\pi_i(x) \;:\; t\in\R^n,\ \lambda\in(\Rp)^k\Bigr\},
\]
where $\rho=(\rho_1,\dots,\rho_k)$ runs over the continuous homomorphisms $(\Rp)^k\to\prod_i\Sym(K_i)$. Each $H_\rho$ is homeomorphic to $\R^{n+k}$, and its linear part is commutative. The group $H_0$ is the only one if and only if all groups $\Sym(K_i)$ are finite.
\end{maintheorem}

\begin{corollary}\label{cor:plane}
The self-framing families in the plane are the families $\{t+\lambda K\}$ of positive homothets of one convex body $K$, for which $\dim H=3$, and the families of parallelograms with two fixed side directions, for which $\dim H=4$.
\end{corollary}

\begin{corollary}\label{cor:max}
A self-framing family in $\R^n$ satisfies $\dim H=n+k$ with $1\le k\le n$. We have $\dim H=2n$ if and only if the family is, up to a linear change of coordinates, the family of all axis-parallel boxes.
\end{corollary}

\subsection{How the framed calculus gives the proof}
Four facts about framed differences carry the proof.
\begin{enumerate}[label=(\roman*)]
\item \emph{Addition.} Reading in a frame is additive: $L_C(A+B)$ is a translate of $L_C(A)+L_C(B)$. So a framed sum can be computed in any frame.
\item \emph{Division.} The framed sum of $q$ copies of $K$ gives $qK$, and the opposite difference $\Delta(K,qK)$ has the coordinate $q^{-1}K_0$. Sums and differences together give all positive multiples (\cref{prop:div}).
\item \emph{Small differences.} If the coordinate $L_B(A)$ is close to $K_0$, then the frames of $A$ and $B$ can be chosen close to each other (\cref{prop:near}). A large difference is a chain of small ones.
\item \emph{Cancellation.} The coordinates $L_B(A)$ and $L_A(B)$ of two opposite small differences satisfy
\[
L_B(A)+L_A(B)\approx K_0+K_0
\]
with an error of second order (\cref{lem:cancel}). This is the analogue for bodies of $(a-b)+(b-a)=0$.
\end{enumerate}
Fact (iv) is the main step. If $E$ is a summand of $K_0$, then the support function of $K_0$ has a kink along the orthogonal complement of the span $V(E)$ of $E-E$. If a small framed difference moved $V(E)$, the kink would produce an error of first order in $L_B(A)+L_A(B)$, which contradicts~(iv). Hence frames can be chosen that preserve all the subspaces $V(E)$ (\cref{prop:invariance}). In such frames the coordinates of framed differences become diagonal, and the decomposition of $\R^n$ is obtained by iterating one framed difference (\cref{sec:proofA}).

\subsection{Relation to the literature}
Families of convex bodies closed under Minkowski addition and dilatation, called \emph{Minkowski classes} when they are also closed in the Hausdorff metric, have been studied mainly under large groups. Alesker \cite{Ale03} proved a density theorem for classes invariant under the full linear group: if the class is generated by one non-symmetric body, then the convex bodies $M$ with $M+T_1=T_2$ for some $T_1,T_2$ in the class are dense. Schneider and Schuster \cite{SS12} studied the analogous question for the rotation group; see also \cite[Section~3.5]{Sch14}. The question considered here is at the opposite end: the class is a single orbit. We are not aware of a previous treatment. If the action is simply transitive, the family modulo translations is a homogeneous convex cone in the sense of Vinberg \cite{Vin63}, and \cref{rem:lie} sketches a proof by Lie theory. The proof given below does not use this theory and does not need simple transitivity.

\section{The calculus of framed positions for convex bodies}\label{sec:prelim}

Throughout, $\cK$ is a family of convex bodies in $\R^n$ that is homogeneous under $H$, as in \cref{thm:A}, and $K_0\in\cK$ is a fixed reference body.

\subsection{Frames, differences and sums}

\begin{definition}\label{def:frames}
A \emph{frame} at $A\in\cK$ is a map $\varphi\in H$ with $\varphi(K_0)=A$. A \emph{framing} is a choice of a frame $\varphi_A$ at every $A\in\cK$, with $\varphi_{K_0}=\id$. Let a framing be given.
\begin{enumerate}[label=(\alph*)]
\item The \emph{coordinate} of a set $M\subseteq\R^n$ in the frame of $B\in\cK$ is $L_B(M)=\varphi_B^{-1}(M)$.
\item A \emph{framed body} is a pair $\fr{\ell}{B}$ with $\ell,B\in\cK$. It describes the body $\dc\fr{\ell}{B}=\varphi_B(\ell)$.
\item The \emph{framed difference} of $A,B\in\cK$ is $\Delta(A,B)=\fr{L_B(A)}{B}$.
\item The \emph{framed sum} of two framed bodies is $P\fs Q=\can(\dc P+\dc Q)$, where $\can(A)=\fr{A}{K_0}$.
\end{enumerate}
\end{definition}

Frames exist by \ref{it:trans}, coordinates of members of $\cK$ belong to $\cK$ by \ref{it:inv}, and framed sums are defined by \ref{it:add}. If $\cK$ is self-framing, there is exactly one framing, and the definitions are those of \cite[Proposition~12.2]{Tsi26}.

\begin{proposition}\label{prop:identity}
For all $A,B\in\cK$ and every framing:
\begin{enumerate}[label=(\alph*)]
\item\label{id:dec} $\dc\Delta(A,B)=A$ and $L_A(A)=K_0$;
\item\label{id:sum} $\Delta(A,B)\fs\Delta(B,A)=\can(A+B)$;
\item\label{id:one} if $\Delta(A,B)=\fr{\ell}{B}$, then $A+B=\varphi_B(\ell)+\varphi_B(K_0)$, so a single framed difference determines $A+B$.
\end{enumerate}
\end{proposition}

\begin{proof}
We have
\[
\varphi_B\bigl(\varphi_B^{-1}(A)\bigr)=A,\qquad \varphi_A^{-1}(A)=K_0 .
\]
This gives \ref{id:dec}, and \ref{id:sum} and \ref{id:one} follow from the definitions.
\end{proof}

The frames cannot be omitted. This is the analogue for bodies of \cite[Theorem~A]{Tsi26}.

\begin{proposition}\label{prop:nofunction}
There is no map $F$ with
\[
F\bigl(L_B(A),\,L_A(B)\bigr)=A+B\qquad\text{for all } A,B\in\cK .
\]
\end{proposition}

\begin{proof}
For $B=A$ both coordinates are $K_0$, for every $A$. Taking $A=K_0$ and $A=2K_0=K_0+K_0$ we would get
\[
2K_0=F(K_0,K_0)=4K_0 ,
\]
which is impossible for a set with interior points.
\end{proof}

\subsection{Rules for coordinates}
We write $M\tr M'$ if $M$ and $M'$ are translates of each other. Let $\lambda_A$ be the linear part of $\varphi_A$, and let $\Lambda$ be the group of linear parts of elements of $H$. Since $H$ contains the translations, $\Lambda=H\cap\GL_n(\R)$, and $\Lambda$ is closed in $\GL_n(\R)$. For $A,B\in\cK$ we call
\[
\theta(A,B)=\lambda_B^{-1}\lambda_A\in\Lambda
\]
the \emph{displacement} of the framed difference $\Delta(A,B)$. It moves the reference body to the coordinate:
\begin{equation}\label{eq:theta}
L_B(A)\tr\theta(A,B)K_0 ,\qquad L_A(B)\tr\theta(A,B)^{-1}K_0 .
\end{equation}

\begin{lemma}\label{lem:rules}
Let $A,B,C\in\cK$, let $M,M'$ be compact convex sets and $c\ge0$.
\begin{enumerate}[label=(\alph*)]
\item\label{ru:add} $L_B(M+M')\tr L_B(M)+L_B(M')$ and $L_B(cM)\tr c\,L_B(M)$.
\item\label{ru:change} $L_C(M)=\varphi_C^{-1}\varphi_B\bigl(L_B(M)\bigr)$.
\item\label{ru:chain} $\theta(B,A)=\theta(A,B)^{-1}$ and $\theta(C,A)=\theta(B,A)\,\theta(C,B)$.
\end{enumerate}
\end{lemma}

\begin{proof}
An affine map $\psi$ with linear part $\mu$ satisfies $\psi(M)\tr\mu M$, and $\mu$ is linear. This gives \ref{ru:add}. The other claims are immediate from the definitions.
\end{proof}

A different framing replaces $\lambda_A$ by $\lambda_A\sigma$ with an element $\sigma$ of
\[
\Stab(K_0)=\{\sigma\in\Lambda : \sigma K_0\tr K_0\},
\]
and every such $\sigma$ occurs. We use the displacement $\theta(A,B)=\lambda_B^{-1}\lambda_A$ for arbitrary frames at $A$ and $B$, also when the frame at $K_0$ is not the identity. In this sense every $\theta\in\Lambda$ is a displacement, namely of $\Delta(\theta K_0,K_0)$ for a frame at $\theta K_0$ with linear part $\theta$.

\subsection{Support functions}
We measure coordinates with support functions. We use the Euclidean inner product and norm, and the operator norm for linear maps. For a nonempty compact convex set $M$ let $h_M(u)=\max_{x\in M}\ip{x,u}$. This function is \emph{sublinear}, that is, subadditive and positively homogeneous; every sublinear function is the support function of a unique such set; and
\begin{equation}\label{eq:supp}
h_{M+M'}=h_M+h_{M'},\qquad h_{cM}=c\,h_M,\qquad h_{\theta M+t}(u)=h_M(\theta^{\top}u)+\ip{t,u}
\end{equation}
for $c\ge0$, linear $\theta$ and $t\in\R^n$; see \cite[Section~1.7]{Sch14}. Let $\cL$ be the space of linear functionals, and write $f\equiv g$ if $f-g\in\cL$. Thus $M\tr M'$ if and only if $h_M\equiv h_{M'}$. The \emph{width}
\[
w_M(u)=h_M(u)+h_M(-u)
\]
is a seminorm, it is additive in $M$ and invariant under translations of $M$, and it vanishes exactly on the orthogonal complement of
\[
V(M)=\Span(M-M).
\]

\begin{lemma}\label{lem:sub}
Let $M$ and $M'$ be nonempty compact convex sets.
\begin{enumerate}[label=(\alph*)]
\item\label{sub:add} If $u\perp V(M)$, then $h_M(u+v)=h_M(u)+h_M(v)$ for all $v$.
\item\label{sub:lip} There is a constant $C$ with $\abs{h_M(u)-h_M(v)}\le C\norm{u-v}$ for all $u,v$.
\item\label{sub:dec} There is a constant $C$ such that for every $u$ there is $p\perp V(M)$ with $\norm{u-p}\le C\,w_M(u)$. If $M$ has interior points, then $w_M(u)\ge c\norm u$ for some $c>0$.
\item\label{sub:dom} If $V(M')\subseteq V(M)$, then $w_{M'}\le C\,w_M$ for some constant $C$.
\item\label{sub:hb} If $0\in M$, then $0\le h_M\le w_M$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \ref{sub:add}, subadditivity gives
\[
h_M(v)\le h_M(u+v)+h_M(-u)=h_M(u+v)-h_M(u).
\]
Part~\ref{sub:lip} holds because $M$ is bounded. For \ref{sub:dec}, let $p$ be the orthogonal projection of $u$ onto $V(M)^\perp$ and $r=u-p\in V(M)$. The seminorm $w_M$ is a norm on $V(M)$, so $w_M(r)\ge c\norm r$, and $w_M(r)=w_M(u)$. In \ref{sub:dom}, with this $p$ we get
\[
w_{M'}(u)\le w_{M'}(p)+w_{M'}(u-p)\le C'\norm{u-p}\le C'C\,w_M(u).
\]
In \ref{sub:hb}, $h_M\ge0$, hence $h_M(u)\le h_M(u)+h_M(-u)$.
\end{proof}

We say that bodies $M_j$ \emph{converge to $M$ up to translation} if there are $t_j$ such that $h_{M_j+t_j}\to h_M$ pointwise.

\begin{lemma}[Compactness]\label{lem:compact}
Let $\theta_j\in\Lambda$ be such that $\theta_jK_0$ converges up to translation to a convex body $M$. Then a subsequence of $(\theta_j)$ converges to some $\theta\in\Lambda$, and $M\tr\theta K_0$. In particular $M\in\cK$.

Consequently, if $A_j,B_j\in\cK$ and the coordinates $L_{B_j}(A_j)$ converge up to translation to a convex body, then the displacements $\theta(A_j,B_j)$ have a subsequence that converges in $\Lambda$.
\end{lemma}

\begin{proof}
Taking widths,
\[
w_{K_0}(\theta_j^\top u)\longrightarrow w_M(u)\qquad\text{for all } u .
\]
Since $w_{K_0}(v)\ge c\norm v$ by \cref{lem:sub}\ref{sub:dec}, the sequence $(\theta_j)$ is bounded, and a subsequence converges to a linear map $\theta$ with $w_{K_0}(\theta^\top u)=w_M(u)$. If $\theta^\top u=0$, then $w_M(u)=0$ and $u=0$. So $\theta$ is invertible, and it lies in the closed group $\Lambda$. Along the subsequence $h_{\theta_jK_0}\to h_{\theta K_0}$, so $h_M-h_{\theta K_0}$ is a pointwise limit of linear functionals, hence linear. The second claim follows from \eqref{eq:theta}.
\end{proof}

\section{The cone generated by framed sums and differences}\label{sec:cone}

\begin{proposition}[Division]\label{prop:div}
Let $q\ge1$ be an integer and $K\in\cK$. Then $qK\in\cK$, and the coordinate of the framed difference $\Delta(K,qK)$ is
\[
L_{qK}(K)\tr q^{-1}K_0 .
\]
\end{proposition}

\begin{proof}
The body $qK=K+\dots+K$ is the framed sum of $q$ copies of $\can(K)$, so it lies in $\cK$. By \cref{lem:rules}\ref{ru:add} and \cref{prop:identity}\ref{id:dec},
\[
q\,L_{qK}(K)\tr L_{qK}(qK)=K_0 .\qedhere
\]
\end{proof}

\begin{figure}[t]
\centering
\includegraphics{figures/fig2.pdf}
\caption{(a)~\Cref{prop:div} for $q=2$: in the frame of $K+K$ the body $K$ is one half of the reference body. (b)~The path from $K_0$ to $A$ used in \cref{prop:invariance}, here with four steps: every framed difference $\Delta(A_{j+1},A_j)$ is small.}\label{fig:chain}
\end{figure}

\begin{proposition}\label{prop:cone}
\begin{enumerate}[label=(\alph*)]
\item\label{cone:closed} If $A_j\in\cK$ converges up to translation to a convex body $M$, then $M\in\cK$.
\item\label{cone:scale} If $A,B\in\cK$ and $c,c'>0$, then $cA+c'B\in\cK$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~\ref{cone:closed} is \cref{lem:compact} for $\theta_j=\lambda_{A_j}$. For \ref{cone:scale} it suffices to show $cA\in\cK$. Coordinates belong to $\cK$, so $q^{-1}K_0\in\cK$ by \cref{prop:div}. The body $K_0\in\cK$ was arbitrary, hence $q^{-1}A\in\cK$ for all $A\in\cK$. Taking sums, $cA\in\cK$ for all rational $c>0$, and for all real $c>0$ by \ref{cone:closed}.
\end{proof}

Let
\[
\cS=\{h_A : A\in\cK\},\qquad \cV=\Span(\cS).
\]
Since $\cK$ is invariant under translations, $\cL\subseteq\cV$. For $\theta\in\Lambda$ and $b\in\cV$ we have $b\circ\theta^\top\in\cV$, by \eqref{eq:supp}.

\begin{proposition}\label{prop:finite}
The space $\cV$ has finite dimension, at most $n^2+n$.
\end{proposition}

\begin{proof}
Let $u_1,\dots,u_m\in\R^n$ be points whose evaluation functionals are linearly independent on $\cV$. We claim that $m\le n^2+n$. The map $\pi\colon\cV\to\R^m$, $\pi(b)=(b(u_i))_i$, is surjective, so the convex cone $T=\pi(\cS)$ spans $\R^m$ and has nonempty interior. Its Hausdorff dimension is therefore $m$. Since $A\tr\lambda_AK_0$, every element of $T$ has the form
\[
\bigl(h_{K_0}(\lambda^\top u_i)+\ip{t,u_i}\bigr)_i\qquad\text{with }\lambda\in\Lambda,\ t\in\R^n .
\]
Hence $T$ is contained in the image of the map
\[
\R^{n\times n}\times\R^n\to\R^m,\qquad (a,t)\mapsto\bigl(h_{K_0}(a^\top u_i)+\ip{t,u_i}\bigr)_i ,
\]
which is Lipschitz by \cref{lem:sub}\ref{sub:lip}. Lipschitz maps do not increase Hausdorff dimension, so $m\le n^2+n$.

It follows that the evaluation functionals span a subspace $W$ of the dual of $\cV$ with $\dim W\le n^2+n$. An element of $\cV$ on which $W$ vanishes is the zero function, so $\cV$ embeds into the dual of $W$.
\end{proof}

For $b\in\cV$ let
\[
\norm b_\ast=\sup_{\norm u\le1}\abs{b(u)} .
\]
This is a norm on $\cV$.

\begin{lemma}\label{lem:coef}
Let $\Gamma$ be a finite subset of $\cV$. There is a constant $C$ such that every $b\in\Span(\Gamma)$ can be written as $b=\sum_{\gamma\in\Gamma}c_\gamma\gamma$ with $\abs{c_\gamma}\le C\norm b_\ast$. Moreover there is a constant $L$ with
\begin{equation}\label{eq:lipV}
\abs{b(x)-b(y)}\le L\,\norm b_\ast\norm{x-y}\qquad(b\in\cV,\ x,y\in\R^n).
\end{equation}
\end{lemma}

\begin{proof}
The map $\R^\Gamma\to\Span(\Gamma)$, $(c_\gamma)\mapsto\sum c_\gamma\gamma$, has a linear right inverse, which is bounded because $\Span(\Gamma)$ has finite dimension. For the second claim take for $\Gamma$ a finite subset of $\cS$ that spans $\cV$ and use \cref{lem:sub}\ref{sub:lip} for its elements.
\end{proof}

\begin{proposition}\label{prop:open}
For all $A\in\cK$ and $b\in\cV$ there is $\eps>0$ such that $h_A+sb\in\cS$ whenever $\abs s\le\eps$.
\end{proposition}

\begin{proof}
Let $B_1,\dots,B_r\in\cK$ be such that the functions $h_{B_i}$ span $\cV$, and let $P=A+B_1+\dots+B_r\in\cK$. If $b=\sum c_ih_{B_i}$, then $h_P+sb$ is the support function of $A+\sum(1+sc_i)B_i$, which lies in $\cK$ for small $\abs s$. So the claim holds for $P$ and all $b\in\cV$. For $A$ we change the frame from $P$ to $A$. The map $\mu=\lambda_A\lambda_P^{-1}\in\Lambda$ satisfies $A\tr\mu P$. Put $b'=b\circ(\mu^{\top})^{-1}\in\cV$. Then
\[
h_A+sb\equiv(h_P+sb')\circ\mu^\top ,
\]
and this is the support function of the image under $\mu$ of a member of $\cK$ for small $\abs s$.
\end{proof}

\begin{definition}
The \emph{closed cone} $\cC$ of $\cK$ is the set of all nonempty compact convex sets $E$ such that $A+E\in\cK$ for all $A\in\cK$.
\end{definition}

Members of $\cC$ may have dimension less than $n$. They have no frame of their own, but they have a coordinate $L_B(E)$ in the frame of every $B\in\cK$.

\begin{lemma}\label{lem:C}
\begin{enumerate}[label=(\alph*)]
\item\label{C:cone} The set $\cC$ contains $\cK$ and all points. It is closed under addition, multiplication by $c\ge0$, translations and all $\theta\in\Lambda$. If $E\in\cC$ and $B\in\cK$, then $L_B(E)\in\cC$. Moreover $h_E\in\cV$ for $E\in\cC$.
\item\label{C:closed} If $h$ is the pointwise limit of functions $h_{E_j}$ with $E_j\in\cC$, then $h=h_E$ for some $E\in\cC$. If $h$ is a function such that $h_A+sh\in\cS$ for some $A\in\cK$ and all $s>0$, then $h=h_E$ for some $E\in\cC$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\ref{C:cone} is immediate from \cref{prop:cone}\ref{cone:scale}. In \ref{C:closed}, $h$ is sublinear as a limit of sublinear functions, so $h=h_E$ for a compact convex set $E$. For $A\in\cK$ the set $A+E$ has interior points and is the limit of $A+E_j\in\cK$, so it lies in $\cK$ by \cref{prop:cone}\ref{cone:closed}. The second claim follows from the first: the functions
\[
s^{-1}h_A+h=s^{-1}(h_A+sh)\in\cS
\]
converge to $h$ for $s\to\infty$, and $\cK\subseteq\cC$.
\end{proof}

\section{Small framed differences}\label{sec:near}

If the coordinate $L_B(A)$ is close to the reference body, then $A$ and $B$ almost coincide in the frame of $B$. The next result says that their frames can then be chosen close to each other, with a linear bound.

\begin{proposition}\label{prop:near}
Let $M\ge0$. There are constants $C,s_0>0$ with the following property. Let $A,B\in\cK$ and $0<s\le s_0$ be such that
\[
h_{L_B(A)}\equiv h_{K_0}+s\,b\quad\text{for some } b \text{ with } \abs{b(u)}\le M\norm u \text{ for all } u.
\]
Then the frame at $A$ can be replaced by another frame at $A$ such that $\norm{\theta(A,B)-1}\le Cs$.
\end{proposition}

We use an elementary estimate. If $\theta$ is a linear map, $\delta=\norm{\theta-1}$ and $m\delta\le1$, then
\begin{equation}\label{eq:pow}
\norm{\theta^m-1-m(\theta-1)}\le(m\delta)^2 .
\end{equation}
This follows by induction on $m$ from the identity
\[
\theta^{m+1}-1-(m+1)(\theta-1)=\bigl(\theta^m-1-m(\theta-1)\bigr)+(\theta^m-1)(\theta-1)
\]
and the bound
\[
\norm{\theta^m-1}\le m\delta+(m\delta)^2\le2m\delta .
\]

\begin{proof}[Proof of \cref{prop:near}]
Changing the frame at $A$ replaces $\theta(A,B)$ by $\theta(A,B)\sigma$ with $\sigma\in\Stab(K_0)$. Suppose that the claim is false. Then for every $j\in\N$ there are $s_j\in(0,1/(j+1)]$, bodies $A_j,B_j\in\cK$ and functions $b_j$ with $\abs{b_j(u)}\le M\norm u$ such that $\theta_j=\theta(A_j,B_j)$ satisfies $h_{\theta_jK_0}\equiv h_{K_0}+s_jb_j$ and
\begin{equation}\label{eq:far}
\norm{\theta_j\sigma-1}>(j+1)s_j\qquad\text{for all }\sigma\in\Stab(K_0).
\end{equation}
Choosing the frames at $A_j$ suitably, we may assume in addition that $\delta_j:=\norm{\theta_j-1}$ satisfies
\begin{equation}\label{eq:min}
\delta_j\le2\norm{\theta_j\sigma-1}\qquad\text{for all }\sigma\in\Stab(K_0).
\end{equation}

\emph{Step 1: we may assume $\delta_j\to0$.} The coordinates $L_{B_j}(A_j)\tr\theta_jK_0$ converge to $K_0$ up to translation. By \cref{lem:compact} a subsequence of $(\theta_j)$ converges to some $x\in\Stab(K_0)$. By \eqref{eq:min} with $\sigma=x^{-1}$ we get
\[
\delta_j\le2\norm{\theta_jx^{-1}-1}\longrightarrow0
\]
along this subsequence.

\emph{Step 2: a limit direction.} After passing to a further subsequence, $\delta_j^{-1}(\theta_j-1)$ converges to a linear map $Y$ with $\norm Y=1$.

\emph{Step 3: for every $s\in(0,1]$ there is $x_s\in\Stab(K_0)$ with $\norm{x_s-1-sY}\le s^2$.} We repeat the same displacement many times. Let $m_j=\lfloor s/\delta_j\rfloor$, so that $m_j\delta_j\le s$ and $m_j\delta_j\to s$. Iterating $h_{\theta_jK_0}\equiv h_{K_0}+s_jb_j$ gives
\[
h_{\theta_j^{m_j}K_0}\equiv h_{K_0}+s_j\sum_{i<m_j}b_j\circ(\theta_j^i)^\top .
\]
By \eqref{eq:pow} we have $\norm{\theta_j^i}\le3$ for $i\le m_j$, so the sum is at most $3Mm_j\norm u$ at $u$. By \eqref{eq:far} with $\sigma=1$,
\[
s_jm_j\le\frac{\delta_jm_j}{j+1}\le\frac1{j+1} .
\]
Hence $\theta_j^{m_j}K_0$ converges to $K_0$ up to translation, and by \cref{lem:compact} a subsequence of $\theta_j^{m_j}$ converges to some $x_s\in\Stab(K_0)$. Passing to the limit in \eqref{eq:pow} gives the estimate.

\emph{Step 4: contradiction.} Let $j$ be large, $\delta=\delta_j$ and $x=x_\delta$. Then $\norm{x-1}\le\delta+\delta^2\le\tfrac12$, so $\norm{x^{-1}}\le2$, and
\[
\norm{\theta_jx^{-1}-1}\le2\norm{\theta_j-x}\le2\bigl(\norm{\theta_j-1-\delta Y}+\delta^2\bigr)=o(\delta).
\]
This contradicts \eqref{eq:min} with $\sigma=x^{-1}$.
\end{proof}

\section{Cancellation of opposite framed differences}\label{sec:inv}

For numbers, the coordinates $a-b$ and $b-a$ of two opposite framed differences cancel. For bodies the coordinates are positive quantities and cannot cancel to zero; the neutral coordinate is $K_0=L_A(A)$. The following lemma shows that they cancel to first order around this value.

\begin{lemma}[Cancellation]\label{lem:cancel}
There is a constant $C$ such that for all $A,B\in\cK$ with $\delta=\norm{\theta(A,B)-1}\le\frac12$
\[
h_{L_B(A)}+h_{L_A(B)}\equiv 2h_{K_0}+r,\qquad \abs{r(u)}\le C\delta^2\norm u\quad(u\in\R^n).
\]
\end{lemma}

\begin{proof}
Let $\theta=\theta(A,B)$ and $u\in\R^n$, and put
\[
u_+=\theta^\top u,\qquad u_-=(\theta^\top)^{-1}u .
\]
By \eqref{eq:theta} the claim holds with
\[
r(u)=h_{K_0}(u_+)+h_{K_0}(u_-)-2h_{K_0}(u).
\]
The function $a=h_{K_0}\circ\theta^\top-h_{K_0}$ belongs to $\cV$, and
\[
r(u)=a(u)-a(u_-).
\]
By \eqref{eq:lipV} applied to $h_{K_0}$ we have $\norm a_\ast\le C\delta$. From $u-u_-=(\theta^\top-1)u_-$ we get
\[
\norm{u_-}\le2\norm u,\qquad \norm{u-u_-}\le2\delta\norm u .
\]
Now \eqref{eq:lipV} applied to $a$ gives, with a new constant,
\[
\abs{r(u)}\le C\delta\norm{u-u_-}\le C\delta^2\norm u .\qedhere
\]
\end{proof}

\begin{figure}[t]
\centering
\includegraphics{figures/fig3.pdf}
\caption{(a)~\Cref{lem:cancel} for the unit square and $\theta(A,B)=\operatorname{diag}(\frac54,\frac45)$: the sum of the opposite coordinates is a square of side $2.05$, against side $2$ for $K_0+K_0$ (dotted). (b)~If a summand $E$ of $K_0$ were moved out of its span, the error would be at least of order $\abs\delta$ and not $\delta^2$.}\label{fig:cancel}
\end{figure}

\begin{lemma}[Summands have kinks]\label{lem:kink}
Let $E\in\cC$. There is a constant $D$ such that for all $A,B\in\cK$ with $\delta=\norm{\theta(A,B)-1}\le\frac12$
\[
w_{\theta(A,B)E}(u)\le D\,\delta^2\norm u\qquad\text{for all } u\perp V(E).
\]
\end{lemma}

\begin{proof}
Since $h_E\in\cV$, \cref{prop:open} gives $\eps>0$ and $K_0'\in\cK$ with
\[
h_{K_0}=h_{K_0'}+\eps h_E ,
\]
so $\eps E$ is a summand of $K_0$. Let $\theta,u_+,u_-$ be as in the proof of \cref{lem:cancel}, let $u\perp V(E)$, and put $\varrho=u_++u_--2u$. Then
\[
\varrho=(\theta^\top-1)^2u_-,\qquad \norm\varrho\le2\delta^2\norm u .
\]
In the following $C$ denotes constants independent of $A$, $B$ and $u$.

\emph{Upper bound.} By \cref{lem:cancel},
\[
h_{K_0}(u_+)+h_{K_0}(u_-)-2h_{K_0}(u)\le C\delta^2\norm u .
\]

\emph{Contribution of $K_0'$.} From $2u=u_++u_--\varrho$ and subadditivity,
\[
2h_{K_0'}(u)\le h_{K_0'}(u_+)+h_{K_0'}(u_-)+h_{K_0'}(-\varrho).
\]
Hence
\[
h_{K_0'}(u_+)+h_{K_0'}(u_-)-2h_{K_0'}(u)\ge-C\delta^2\norm u .
\]

\emph{Contribution of $E$.} Let $p=u_+-u$ and $q=u_--u$, so $p+q=\varrho$. By \cref{lem:sub}\ref{sub:add},
\[
h_E(u_+)=h_E(u)+h_E(p),\qquad h_E(u_-)=h_E(u)+h_E(q).
\]
Moreover
\[
h_E(-p)=h_E(q-\varrho)\le h_E(q)+h_E(-\varrho).
\]
Therefore
\[
\begin{aligned}
h_E(u_+)+h_E(u_-)-2h_E(u)&=h_E(p)+h_E(q)\\
&\ge w_E(p)-h_E(-\varrho)\\
&\ge w_E(u_+)-C\delta^2\norm u,
\end{aligned}
\]
where we used $w_E(u_+)\le w_E(u)+w_E(p)=w_E(p)$.

Since $h_{K_0}=h_{K_0'}+\eps h_E$, the three estimates give
\[
\eps\,w_{\theta E}(u)=\eps\,w_E(u_+)\le C\delta^2\norm u .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:growth}
Let $E\in\cC$. There is a constant $D$ such that for all $\theta\in\Lambda$ with $\delta=\norm{\theta-1}\le\frac12$ and all $u\in\R^n$
\[
w_{\theta E}(u)\le(1+D\delta)\,w_E(u)+D\delta^2\norm u .
\]
\end{lemma}

\begin{proof}
Every $\theta\in\Lambda$ is a displacement, so \cref{lem:kink} applies to it. Choose $p\perp V(E)$ with $\norm{u-p}\le C\,w_E(u)$ by \cref{lem:sub}\ref{sub:dec}; then $\norm p\le C\norm u$ with another constant. \Cref{lem:kink} bounds $w_{\theta E}(p)$ by $C\delta^2\norm u$, and with $r=u-p$
\[
\begin{aligned}
w_{\theta E}(r)=w_E(\theta^\top r)&\le w_E(r)+w_E\bigl((\theta^\top-1)r\bigr)\\
&\le w_E(u)+C\delta\norm r\\
&\le(1+C\delta)\,w_E(u).
\end{aligned}\qedhere
\]
\end{proof}

\begin{proposition}[Good frames]\label{prop:invariance}
At every $A\in\cK$ there is a frame whose linear part $\lambda$ satisfies
\[
\lambda V(E)=V(E)\qquad\text{for all } E\in\cC .
\]
\end{proposition}

\begin{proof}
We go from $K_0$ to $A$ in small steps (\cref{fig:chain}(b)). For $s\in[0,1]$ let
\[
A_s=(1-s)K_0+sA ,
\]
which lies in $\cK$ by \cref{prop:cone}, and let $b=h_A-h_{K_0}$, so that $h_{A_s}=h_{K_0}+sb$. The widths of the bodies $A_s$ are bounded above and below by fixed positive multiples of the norm. Hence there is $R$ such that $\norm\mu\le R$ and $\norm{\mu^{-1}}\le R$ whenever $\mu\in\Lambda$ and $\mu K_0\tr A_s$ for some $s\in[0,1]$; this follows from $w_{K_0}(\mu^\top u)=w_{A_s}(u)$.

Let $C$ and $s_0$ be the constants of \cref{prop:near} for the bound $M=R\norm b_\ast$, let $m\ge1/s_0$ be an integer with $C/m\le\frac12$, and put $\eta=C/m$. We choose frames at the bodies $A_{j/m}$ with linear parts $\mu_0=1,\mu_1,\dots,\mu_m$ such that all displacements
\begin{equation}\label{eq:chain}
\theta_j=\mu_j^{-1}\mu_{j+1}\quad\text{of the differences }\Delta(A_{(j+1)/m},A_{j/m})\text{ satisfy } \norm{\theta_j-1}\le\eta .
\end{equation}
Suppose that $\mu_j$ has been chosen. The coordinate of $A_{(j+1)/m}$ in the frame at $A_{j/m}$ is a translate of $\mu_j^{-1}A_{(j+1)/m}$, and
\[
h_{\mu_j^{-1}A_{(j+1)/m}}=\bigl(h_{A_{j/m}}+\tfrac1m\,b\bigr)\circ(\mu_j^{\top})^{-1}\equiv h_{K_0}+\tfrac1m\,b\circ(\mu_j^{\top})^{-1},
\]
where $\norm{b\circ(\mu_j^\top)^{-1}}_\ast\le M$. So \cref{prop:near} gives a frame at $A_{(j+1)/m}$ with \eqref{eq:chain}.

Let $E\in\cC$, let $D$ be the constant of \cref{lem:growth}, and let $u\perp V(E)$. Then $\alpha_j=w_{\mu_jE}(u)=w_E(\mu_j^\top u)$ satisfies $\alpha_0=0$. Since $\mu_{j+1}^\top u=\theta_j^\top\mu_j^\top u$, \cref{lem:growth} gives
\[
\alpha_{j+1}\le(1+D\eta)\,\alpha_j+D\eta^2R\norm u .
\]
Therefore
\[
w_{\mu_mE}(u)\le m\,D\eta^2R\norm u\,(1+D\eta)^m\le\frac{DC^2R\norm u\,e^{DC}}{m}.
\]
The maps $\mu_m=\mu_m^{(m)}$ do not depend on $E$ and $u$, and $\mu_m^{(m)}K_0\tr A$. By \cref{lem:compact} a subsequence converges, as $m\to\infty$, to some $\lambda\in\Lambda$ with $\lambda K_0\tr A$, and $w_{\lambda E}(u)=0$ for all $E\in\cC$ and $u\perp V(E)$. This means $\lambda V(E)\subseteq V(E)$, with equality because $\lambda$ is invertible. Composing $\lambda$ with a translation gives the required frame.
\end{proof}

A framing is called \emph{good} if all its linear parts $\lambda_A$ preserve all subspaces $V(E)$ with $E\in\cC$. From now on we use a good framing. Then all displacements $\theta(A,B)$ preserve these subspaces, and $V(L_B(E))=V(E)$ for all $B\in\cK$ and $E\in\cC$: the span of a set in $\cC$ is the same in every frame.

\section{Comparison of summands, and atoms}\label{sec:atoms}

\begin{proposition}\label{prop:dom}
Let $E,E'\in\cC$ with $V(E)\subseteq V(E')$. Then there are $s>0$ and $F\in\cC$ with $E'=sE+F$.
\end{proposition}

\begin{proof}
Let $\cF=\{G\in\cC : V(G)\subseteq V(E')\}$. This is a convex cone containing all points, $E$ and $E'$. Let $\Gamma\subset\cF$ be a finite set such that the functions $h_G$, $G\in\Gamma$, have the same span as all $h_G$ with $G\in\cF$, and let $E''=E'+\sum_{G\in\Gamma}G$.

\emph{Claim: for every $M\ge0$ there is $s>0$ such that $sG$ is a summand of $E''$ with complement in $\cC$ for all $G\in\cF$ with $w_G(u)\le M\norm u$.} We may translate $G$ so that $0\in G$. Then $0\le h_G\le w_G$ by \cref{lem:sub}\ref{sub:hb}, so $\norm{h_G}_\ast\le M$. By \cref{lem:coef}, $h_G=\sum_{G'\in\Gamma}c_{G'}h_{G'}$ with $\abs{c_{G'}}\le CM$, where $C$ depends only on $\Gamma$. If $sCM\le1$, then $h_{E''}-sh_G$ is the support function of $E'+\sum(1-sc_{G'})G'\in\cC$.

For $j\ge1$ let
\[
A_j=j^{-1}K_0+E',\qquad B_j=j^{-1}K_0+E'' .
\]
These are members of $\cK$. We take the coordinate of $E$ in the frame of $A_j$ and decode it in the frame of $B_j$. The result is, up to translation, $E_j=\nu_jE$ with $\nu_j=\lambda_{B_j}\lambda_{A_j}^{-1}$, and $\nu_jA_j\tr B_j$. Since the framing is good, $V(E_j)=V(E)\subseteq V(E')$, so $E_j\in\cF$. By \cref{lem:sub}\ref{sub:dom} there is $C$ with $w_E\le C\,w_{E'}$, hence
\[
\begin{aligned}
w_{E_j}=w_E\circ\nu_j^\top&\le C\,w_{A_j}\circ\nu_j^\top\\
&=C\,w_{B_j}\le C\,(w_{K_0}+w_{E''}).
\end{aligned}
\]
So the widths of the sets $E_j$ have a common bound, and the claim gives $s>0$, independent of $j$, with
\[
E''=s\,\nu_jE+F_j,\qquad F_j\in\cC .
\]
Now we go back to the frame of $A_j$. Applying $\nu_j^{-1}$ and using $\nu_j^{-1}B_j\tr A_j$ we get
\[
\begin{aligned}
j^{-1}K_0+E'=A_j&\tr\nu_j^{-1}\bigl(j^{-1}K_0+E''\bigr)\\
&\tr j^{-1}\nu_j^{-1}K_0+sE+\nu_j^{-1}F_j .
\end{aligned}
\]
Therefore $j^{-1}h_{K_0}+h_{E'}-sh_E$ is the support function of a member of $\cC$ for every $j$. For $j\to\infty$ the claim follows from \cref{lem:C}\ref{C:closed}.
\end{proof}

\begin{definition}
An \emph{atom} is a set $E\in\cC$ with more than one point such that $V(E')=V(E)$ for every $E'\in\cC$ with more than one point and $V(E')\subseteq V(E)$.
\end{definition}

For $E,E'\in\cC$, where $E$ has more than one point, let $s(E',E)$ be the largest $s\ge0$ such that $E'=sE+F$ with $F\in\cC$. The maximum exists by \cref{lem:C}\ref{C:closed} and because $w_{E'}\ge s\,w_E$.

\begin{lemma}\label{lem:atoms}
\begin{enumerate}[label=(\alph*)]
\item\label{at:mult} If $E$ is an atom, $E'\in\cC$ and $V(E')\subseteq V(E)$, then $E'\tr sE$ for some $s\ge0$.
\item\label{at:ex} For every $E'\in\cC$ with more than one point there is an atom $E$ with $V(E)\subseteq V(E')$.
\item\label{at:sum} Every member of $\cC$ is a translate of a finite sum of atoms.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{at:mult} Let $s=s(E',E)$ and $E'=sE+F$. Then $V(F)\subseteq V(E)$. If $F$ is not a point, then $V(F)=V(E)$ because $E$ is an atom, and by \cref{prop:dom} a positive multiple of $E$ is a summand of $F$, against the maximality of $s$.

\ref{at:ex} Among all $E\in\cC$ with more than one point and $V(E)\subseteq V(E')$ choose one for which $\dim V(E)$ is minimal.

\ref{at:sum} We use induction on $\dim V(E')$. If it is $0$, then $E'$ is a point. Otherwise let $E$ be an atom as in \ref{at:ex}, let $s=s(E',E)$, which is positive by \cref{prop:dom}, and let $E'=sE+F$. Then $V(F)\subseteq V(E')$. If equality held, then $V(E)\subseteq V(F)$, and \cref{prop:dom} would again contradict the maximality of $s$. So $\dim V(F)<\dim V(E')$, and $F$ is a translate of a sum of atoms by induction. As positive multiples of atoms are atoms, the claim follows.
\end{proof}

\section{Proof of Theorem \ref{thm:A}}\label{sec:proofA}

By \cref{lem:atoms}\ref{at:sum} we can write $K_0\tr E_1+\dots+E_k$ with atoms $E_i$. We choose $k$ minimal. Since $K_0$ has interior points, $k\ge1$ and $\sum_iV(E_i)=\R^n$. Put $V_i=V(E_i)$.

\medskip
\noindent\emph{Step 1: the functions $h_{E_1},\dots,h_{E_k}$ are linearly independent modulo $\cL$.} Suppose that $\sum c_ih_{E_i}\in\cL$ with $c\neq0$. Choose an index $i_0$ with $\abs{c_{i_0}}$ maximal. Then
\[
h_{K_0}\equiv\sum_{i=1}^k\Bigl(1-\frac{c_i}{c_{i_0}}\Bigr)h_{E_i},
\]
so $K_0$ is a translate of a sum of multiples of the $E_i$ with nonnegative coefficients, and the coefficient of $E_{i_0}$ is zero. This contradicts the minimality of $k$.

\medskip
\noindent\emph{Step 2: framed differences have diagonal coordinates.} Let $A\in\cK$. Since $\lambda_A$ preserves $V_i$, \cref{lem:atoms}\ref{at:mult} gives numbers $x_i(A)$ with
\begin{equation}\label{eq:diag}
\lambda_AE_i\tr x_i(A)E_i,\qquad A\tr\lambda_AK_0\tr\sum_{i=1}^kx_i(A)E_i ,
\end{equation}
and $x_i(A)>0$ because $\lambda_A$ is invertible. It follows that
\begin{equation}\label{eq:diagdiff}
L_B(A)\tr\sum_{i=1}^k\frac{x_i(A)}{x_i(B)}\,E_i\qquad(A,B\in\cK).
\end{equation}
Conversely, let $y_1,\dots,y_k>0$ and $\eps=\min y_i$. Then
\[
\sum_{i=1}^ky_iE_i\tr\eps K_0+\sum_{i=1}^k(y_i-\eps)E_i\in\cK .
\]
Therefore
\begin{equation}\label{eq:S}
\cK=\Bigl\{t+\sum_{i=1}^ky_iE_i : t\in\R^n,\ y_i>0\Bigr\}.
\end{equation}

\medskip
\noindent\emph{Step 3: iterating one framed difference splits $\R^n$.} We show that the sum $V_1+\dots+V_k=\R^n$ is direct. Fix $i$, let $A=K_0+E_i\in\cK$, and let $\lambda=\lambda_A$ be the displacement of $\Delta(A,K_0)$. By \eqref{eq:diag} and Step~1, $\lambda E_i\tr2E_i$ and $\lambda E_j\tr E_j$ for $j\neq i$. Let $\norm{\cdot}_j$ be the norm on $V_j$ with unit ball $E_j-E_j$. Then
\begin{equation}\label{eq:norms}
\norm{\lambda v}_i=2\norm v_i\ (v\in V_i),\qquad \norm{\lambda v}_j=\norm v_j\ (v\in V_j,\ j\neq i);
\end{equation}
see \cref{fig:iterate}. Let $v\in V_i\cap\sum_{j\neq i}V_j$, and write $v=\sum_{j\ne i}v_j$ with $v_j\in V_j$. By \eqref{eq:norms} the sequence $\lambda^mv=\sum_{j\neq i}\lambda^mv_j$ is bounded, whereas
\[
\norm{\lambda^mv}_i=2^m\norm v_i .
\]
Hence $v=0$.

\begin{figure}[t]
\centering
\includegraphics{figures/fig4.pdf}
\caption{Step~3 for a parallelogram $K_0=E_1+E_2$ and $i=1$. The displacement $\lambda$ of $\Delta(K_0+E_1,K_0)$ doubles the vectors of $V_1$ and keeps the length of the vectors of $V_2$. Under iteration the two directions separate.}\label{fig:iterate}
\end{figure}

\medskip
\noindent\emph{Step 4: conclusion.} By Step~3, $\R^n=V_1\oplus\dots\oplus V_k$ with $V_i\neq0$, so $1\le k\le n$. A translate $K_i$ of $E_i$ is contained in $V_i=\Span(E_i-E_i)$, and it is a convex body in $V_i$. By \eqref{eq:S}, $\cK=\cK(K_1,\dots,K_k)$.

\medskip
\noindent\emph{Step 5: uniqueness.} Suppose that $\cK=\cK(K_1,\dots,K_k)$ for some decomposition. By the definition of $\cC$, it consists of the sets $t+\sum y_iK_i$ with $y_i\ge0$, and
\[
V\Bigl(t+\sum_iy_iK_i\Bigr)=\bigoplus_{y_i>0}V_i .
\]
Hence the atoms are exactly the sets $t+yK_i$ with $y>0$. They depend only on $\cK$, which proves the uniqueness statement. \qed

\section{The explicit calculus and the groups}\label{sec:proofB}

\begin{proof}[Proof of \cref{thm:C}]
The frame at $B=b+\sum\beta_iK_i$ in the group $H_0$ and its inverse are
\[
\varphi_B(x)=b+\sum_i\beta_i\pi_i(x),\qquad \varphi_B^{-1}(x)=\sum_i\beta_i^{-1}\pi_i(x-b).
\]
Applying the inverse to $A=a+\sum\alpha_iK_i$ gives \eqref{eq:diff}. By \cref{prop:identity}\ref{id:sum} the framed sum of the two differences is $\can(A+B)$, and $\alpha_iK_i+\beta_iK_i=(\alpha_i+\beta_i)K_i$ because $K_i$ is convex. This gives \eqref{eq:sum}.
\end{proof}

\begin{example}\label{ex:rect}
For the rectangles of \cref{fig:frames}, $K_0=[0,1]^2$, $a=(0,0)$, $(\alpha_1,\alpha_2)=(3,2)$, $b=(2,1)$ and $(\beta_1,\beta_2)=(\frac32,4)$. The formula \eqref{eq:diff} gives
\begin{align*}
\Delta(A,B)&=\bigl[\,\text{corner }(-\tfrac43,-\tfrac14),\ \text{sides }2,\tfrac12\,\bigr]_B,\\
\Delta(B,A)&=\bigl[\,\text{corner }(\tfrac23,\tfrac12),\ \text{sides }\tfrac12,2\,\bigr]_A .
\end{align*}
The sides are inverse to each other. Decoding the first difference in the frame of $B$ gives the corner and the sides
\[
(2,1)+\bigl(\tfrac32\cdot(-\tfrac43),\,4\cdot(-\tfrac14)\bigr)=(0,0),\qquad \tfrac32\cdot2=3,\quad 4\cdot\tfrac12=2 ,
\]
which is $A$. The framed sum has corner $(2,1)$ and sides $\frac92$ and $6$.
\end{example}

\begin{remark}[Exact cancellation]
With $H_0$ the coordinates of opposite differences satisfy
\[
\log\frac{\alpha_i}{\beta_i}+\log\frac{\beta_i}{\alpha_i}=0 ,
\]
which is exactly the rule $(a-b)+(b-a)=0$ for the numbers $\log\alpha_i$ and $\log\beta_i$. \Cref{lem:cancel} is the form of this rule that is available before the structure of $\cK$ is known: for $x=1+\delta$ one has
\[
x+x^{-1}=2+\frac{\delta^2}{1+\delta} .
\]
\end{remark}

\begin{proof}[Proof of \cref{thm:B}]
Let $K_0=\sum K_i$. We first note that in $t+\sum\lambda_iK_i$ the numbers $\lambda_i$ are determined by the set, since its image under $\pi_i$ is a translate of $\lambda_iK_i$ and has volume $\lambda_i^{\dim V_i}\operatorname{vol}(K_i)$ in $V_i$.

\emph{The groups $H_\rho$ have the stated properties.} Let
\[
\mu_\lambda=\sum_{i=1}^k\lambda_i\,\rho_i(\lambda)\,\pi_i .
\]
Then $\mu_\lambda\mu_{\lambda'}=\mu_{\lambda\lambda'}$, and $\mu_\lambda K_i$ is a translate of $\lambda_iK_i$. So $H_\rho$ is a group that preserves $\cK$ and acts transitively. If $x\mapsto t+\mu_\lambda x$ fixes $K_0$, then $\lambda=1$, $\mu_\lambda=1$ and $t=0$. Hence the action is simply transitive. To see that $H_\rho$ is closed, let $\mu_{\lambda^{(j)}}$ converge to an invertible map. Restricting to $V_i$ and taking determinants, and using that elements of the compact group $\Sym(K_i)$ have determinant $\pm1$, we find that $(\lambda^{(j)}_i)^{\dim V_i}$ converges to a positive number. So $\lambda^{(j)}$ converges in $(\Rp)^k$, and the limit of $\mu_{\lambda^{(j)}}$ is some $\mu_\lambda$ by continuity of $\rho$. The same argument shows that $(t,\lambda)\mapsto(x\mapsto t+\mu_\lambda x)$ is a homeomorphism from $\R^n\times(\Rp)^k$ onto $H_\rho$.

\emph{There are no other groups.} Let $H$ be closed, contain the translations and act simply transitively on $\cK$. Then there is only one framing, and by \cref{prop:invariance} it is good. For $\lambda\in(\Rp)^k$ let $\mu_\lambda\in\Lambda$ be the linear part of the frame at $\sum\lambda_iK_i$. The bodies $K_i$ are atoms, so \eqref{eq:diag} shows that $\mu_\lambda K_i$ is a translate of $x_iK_i$, and $x=\lambda$ because the coefficients are determined by the set. In particular $\mu_\lambda V_i=V_i$, and
\[
\rho_i(\lambda)=\lambda_i^{-1}\,\mu_\lambda|_{V_i}
\]
belongs to $\Sym(K_i)$. Since $\mu_\lambda\mu_{\lambda'}$ maps $K_0$ to a translate of $\sum\lambda_i\lambda'_iK_i$, uniqueness of frames gives $\mu_\lambda\mu_{\lambda'}=\mu_{\lambda\lambda'}$, so each $\rho_i$ is a homomorphism. It is continuous: if $\lambda^{(j)}\to\lambda$, then by \cref{lem:compact} every subsequence of $\mu_{\lambda^{(j)}}$ has a further subsequence that converges to an element of $\Lambda$ mapping $K_0$ to a translate of $\sum\lambda_iK_i$, and this element is $\mu_\lambda$. Every element of $\Lambda$ is some $\mu_\lambda$, so $H=H_\rho$.

\emph{Uniqueness of $H_0$.} The groups $H_\rho$ and $H_{\rho'}$ are different if $\rho\neq\rho'$. The group $\Sym(K_i)$ is a compact Lie group. If it is infinite, it contains a nontrivial one-parameter group $\tau$, and $\rho_i(\lambda)=\tau(\log\lambda_i)$ gives a group $H_\rho\ne H_0$. If it is finite, every continuous homomorphism from the connected group $(\Rp)^k$ to it is trivial.
\end{proof}

\begin{proof}[Proof of \cref{cor:plane,cor:max}]
By \cref{thm:A,thm:B}, $\dim H=n+k$ with $1\le k\le n$. For $n=2$ either $k=1$, or $k=2$ and $K_1,K_2$ are segments in two different directions. If $k=n$, then all $V_i$ are lines and all $K_i$ are segments, and a linear map sending $V_i$ to the $i$-th coordinate axis sends $\cK$ to the family of all axis-parallel boxes.
\end{proof}

\begin{remark}[Sketch of a proof by Lie theory]\label{rem:lie}
Suppose that the action is simply transitive. By \cref{prop:open}, the image $\Omega$ of $\cS$ in $\cV/\cL$ is an open convex cone that contains no line, and $\Lambda$ acts on it simply transitively. So $\Lambda$ is contractible. Let $X\ne0$ be a nilpotent element of its Lie algebra, and choose $u$ with $v=X^\top u\ne0$ and $X^{\top}v=0$. For $A\in\cK$ the function $s\mapsto w_A(u+sv)$ is a matrix coefficient of $\exp(sX)$ on a space of finite dimension, hence an exponential polynomial, and it is asymptotic to $\abs s\,w_A(v)$ for $s\to\pm\infty$. This forces $w_A(v)=0$, a contradiction. Thus the Lie algebra contains no nilpotent matrices, and a contractible linear group with this property is commutative. A cone without lines on which a commutative linear group acts simply transitively is an orthant, and its extreme rays give the bodies $K_i$.
\end{remark}

\section{Limits of the calculus, and questions}\label{sec:ex}

The following examples show that \cref{thm:A} fails if the group is not closed, if the family is not closed under addition, or if the action is not transitive.

\begin{example}[The group must be closed]
Let $n=1$ and let $H$ be the group of maps $x\mapsto\alpha x+\beta$ with $\alpha\in\Q$, $\alpha>0$ and $\beta\in\R$. It acts simply transitively on the intervals of positive rational length, and this family is closed under Minkowski addition. All identities of \cref{prop:identity} hold for it. But it is not of the form \eqref{eq:box}, since the lengths do not fill $\Rp$.
\end{example}

\begin{example}[Framed differences without framed sums]
The group of maps $x\mapsto t+\mu x$, with $\mu$ lower triangular with positive diagonal, is closed and acts simply transitively on the ellipsoids in $\R^n$, by the Cholesky decomposition. So every ellipsoid can be read in the frame of every other one, and framed differences are defined. For $n\ge2$ the sum of two ellipsoids is in general not an ellipsoid (\cref{fig:gallery}(e)), and the framed sum leaves the family.
\end{example}

\begin{example}[Framed sums without framed differences]
Let $S$ be a segment and $D$ a disc in the plane. The stadiums $t+\lambda S+\mu D$ with $\lambda,\mu>0$ are closed under Minkowski addition (\cref{fig:gallery}(d)). This family is not of the form \eqref{eq:box}: for $k=1$ all members would be homothetic, and for $k=2$ they would be parallelograms. By \cref{thm:A}, no closed group of affine maps containing the translations preserves the family and acts transitively on it, so stadiums cannot serve as frames for each other; compare \cite[Section~12.3]{Tsi26}.
\end{example}

\begin{remark}[Families without translations]
Let $\Lambda$ be a closed subgroup of $\GL_n(\R)$ that acts transitively on a family $\cK'$ of convex bodies closed under Minkowski addition. Then \cref{thm:A} applies to $\{A+t : A\in\cK',\ t\in\R^n\}$ and the group generated by $\Lambda$ and the translations. Hence the members of $\cK'$ are translates of generalised boxes.
\end{remark}

\begin{remark}[Other additions]
In \cite[Definition~8.1]{Tsi26} the addition of objects is arbitrary. \Cref{thm:A} is specific to Minkowski addition. For $p\ge1$ and convex bodies containing the origin in their interior, Firey's sum $A+_pB$ is defined by
\[
h_{A+_pB}^p=h_A^p+h_B^p ,
\]
see \cite{Fir62}. For $p=2$ the ellipsoids centred at the origin are closed under $+_2$, because $h^2$ runs through the positive definite quadratic forms, and the lower triangular matrices with positive diagonal act simply transitively on them. So the calculus of framed positions applies to centred ellipsoids with the addition $+_2$, although they are not boxes. In the proof, \cref{lem:kink} fails: the square of a support function has no kink along its zero set.
\end{remark}

\begin{question}
For $p>1$, which families of convex bodies containing the origin in their interior are closed under $+_p$ and homogeneous under a closed subgroup of $\GL_n(\R)$? For $p=2$ the examples include the families given by homogeneous cones of positive definite matrices. Are there examples for $p\ne2$ besides those obtained from \eqref{eq:box} by replacing the sum of the bodies $\lambda_iK_i$ by their $p$-sum?
\end{question}

\begin{question}
Suppose that $\cK$ is closed under Minkowski addition and that $H$ acts on $\cK$ with finitely many orbits, or with a compact space of orbits, so that finitely many or compactly many reference bodies are needed. Is $\cK$ contained in a family of the form $\{t+\sum\lambda_iK_i\}$ with finitely many compact convex sets $K_i$?
\end{question}

\section{Formal verification}\label{sec:lean}

The existence part of \cref{thm:A} has been formalised in Lean~4 \cite{dMU21} with the library Mathlib \cite{mathlib}, together with its converse and the basic identities of the framed calculus. The main statement is the following, up to the names of variables; here \lean{E} is any real inner product space of finite dimension, and \lean{IsConvexBody} means compact, convex and with nonempty interior.

\begin{small}
\begin{alltt}
structure IsHomogeneousFamily (K : Set (Set E))
    (H : Subgroup (E \(\simeq\)\textsuperscript{a}[\(\R\)] E)) : Prop where
  nonempty : K.Nonempty
  body : \(\forall\) A \(\in\) K, IsConvexBody A
  closed : \(\forall\) (h : \(\N\) \(\to\) E \(\simeq\)\textsuperscript{a}[\(\R\)] E) (g : E \(\simeq\)\textsuperscript{a}[\(\R\)] E), (\(\forall\) n, h n \(\in\) H) \(\to\)
    (\(\forall\) x, Tendsto (fun n => h n x) atTop (nhds (g x))) \(\to\) g \(\in\) H
  translations : \(\forall\) t : E, AffineEquiv.constVAdd \(\R\) E t \(\in\) H
  add : \(\forall\) A \(\in\) K, \(\forall\) B \(\in\) K, A + B \(\in\) K
  map : \(\forall\) h \(\in\) H, \(\forall\) A \(\in\) K, h '' A \(\in\) K
  transitive : \(\forall\) A \(\in\) K, \(\forall\) B \(\in\) K, \(\exists\) h \(\in\) H, h '' A = B

theorem IsHomogeneousFamily.isGeneralisedBoxes
    (h : IsHomogeneousFamily K H) : IsGeneralisedBoxes K
\end{alltt}
\end{small}

The predicate \lean{IsGeneralisedBoxes K} asserts that there are a number \lean{k}, submodules \lean{W i} of \lean{E} indexed by \lean{Fin k}, all nonzero and with \lean{DirectSum.IsInternal W}, and sets \lean{C i} contained in \lean{W i} and convex bodies there, such that \lean{K} is the set of all $\{t\}+\sum_iy_i\,C_i$ with $y_i>0$. Closedness of \lean{H} is expressed by pointwise convergence of sequences, which describes the usual topology of the affine group. The theorem \lean{conjecture\_12\_4} is the original conjecture, with the uniqueness condition~\ref{it:simple} of \cref{def:self} as a hypothesis. The theorem \lean{selfFraming\_iff} states that a family is self-framing for some group if and only if it is a family of generalised boxes, and \lean{exists\_selfFraming} shows on the example of compact intervals that the hypotheses can be satisfied.

Coordinates, framed differences and framed sums are the definitions \lean{loc}, \lean{framedDiff} and \lean{framedSum}, and \lean{IsFraming} is \cref{def:frames}, without the normalisation $\varphi_{K_0}=\id$, which is not needed there. The signature identity reads
\begin{small}
\begin{alltt}
theorem framed_identity (\(\varphi\)) (K\(\sb0\) A B : Set E) :
    framedSum \(\varphi\) K\(\sb0\) (framedDiff \(\varphi\) A B) (framedDiff \(\varphi\) B A) = can \(\varphi\) K\(\sb0\) (A + B)
\end{alltt}
\end{small}

The development is one file, \lean{SelfFraming.lean}, with 2949 lines and 132 lemmas and theorems. It was checked with Lean~4.34.1 and Mathlib~v4.34.1. It contains no \lean{sorry} and declares no axiom. The command \lean{\#print axioms} reports only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound} for the main theorems, and the compiled file was replayed by the separate checker \lean{leanchecker}. \Cref{tab:lean} gives the correspondence with the text. The formal proof of the classification is written for support functions: a displacement $\theta$ appears there through its transpose $g=\theta^\top$, and $h_{\theta M}$ as the composition $h_M\circ g$. The argument is the one given here, except in Step~3 of \cref{sec:proofA}, where the formal proof iterates the transposed map and passes to a limit. The SHA-256 fingerprint of the file is
\begin{center}
\texttt{\footnotesize 886956890507341c2912d6147c59f6d29d3633e7ece8b241314448536af465cd}.
\end{center}

The following parts are proved in this article but are not formalised: the uniqueness statement in \cref{thm:A}, the bounds on $k$ and on $\dim\cV$, \cref{thm:C,thm:B}, the corollaries, and the examples and remarks.

\begin{table}[t]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean name \\
\midrule
\cref{def:frames} & \lean{IsFraming}, \lean{loc}, \lean{framedDiff}, \lean{framedSum} \\
\cref{prop:identity}(a), (b) & \lean{dec\_framedDiff}, \lean{framed\_identity} \\
\cref{prop:nofunction} & \lean{no\_function\_of\_coordinates} \\
\cref{lem:rules}(a), first part & \lean{loc\_add} \\
\cref{lem:sub} & \lean{IsSublin.exists\_decomp}, \lean{IsSublin.exists\_dom} \\
\cref{lem:compact} & \lean{Fam.compact} \\
\cref{prop:div}, coordinate & \lean{IsFraming.loc\_smul} \\
\cref{prop:cone} & \lean{Fam.closedS}, \lean{Fam.smul} \\
\cref{prop:finite} & \lean{Fam.card\_le}, \lean{Fam.finite\_span} \\
\cref{lem:coef}, \cref{prop:open} & \lean{span\_coef}, \lean{Fam.lip\_span}, \lean{Fam.isOpen} \\
\cref{lem:C} & \lean{Fam.cone}, \lean{Fam.cone\_sublin}, \lean{Fam.closed\_cone} \\
\cref{prop:near} & \lean{Fam.near\_id} \\
\cref{lem:cancel} & \lean{Fam.cancellation} \\
\cref{lem:kink,lem:growth} & \lean{Fam.kink}, \lean{Fam.exists\_good} \\
\cref{prop:invariance} & \lean{Fam.invariance} \\
\cref{prop:dom} & \lean{Fam.dom\_cone} \\
\cref{lem:atoms} & \lean{Fam.atom\_mult}, \lean{Fam.exists\_atom}, \lean{Fam.exists\_rep} \\
\cref{sec:proofA} & \lean{Fam.rep\_indep}, \lean{Fam.classification} \\
\cref{thm:A}, existence & \lean{IsHomogeneousFamily.isGeneralisedBoxes} \\
{\cite[Conjecture~12.4]{Tsi26}} & \lean{conjecture\_12\_4} \\
Converse, for $H_0$ & \lean{IsGeneralisedBoxes.isSelfFraming}, \lean{selfFraming\_iff} \\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{Correspondence between the text and the Lean development. All names are in the namespace \lean{SelfFraming}.}\label{tab:lean}
\end{table}

\subsection*{Acknowledgements}
The proof of \cref{thm:A}, its Lean formalisation, the figures and the first draft of this text were produced with the artificial-intelligence assistant Claude (Anthropic), at the author's request and starting from the calculus and the conjecture stated in \cite{Tsi26}. The author takes responsibility for the content of the article.

\end{document}